\documentclass[12pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[margin=25mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\sep}{sep}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Res}{Res}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\title[Root separation in one-parameter families]{Root separation in one-parameter families\\of integer polynomials}
\author{}
\thanks{Tomislav Pejkovi\'c proposed the topic and guided the research presented in this paper. Department of Mathematics, Faculty of Science, University of Zagreb, Bijeni\v{c}ka cesta~30, 10000 Zagreb, Croatia (\texttt{pejkovic@math.hr}).}
\date{}
\hypersetup{pdftitle={Root separation in one-parameter families of integer polynomials},pdfauthor={},pdfkeywords={root separation, integer polynomials, polynomial families, irreducible polynomials}}
\begin{document}

\begin{abstract}
For every $n\ge2$ we construct irreducible integer polynomials of degree
$n$ and arbitrarily large height $H$ with two roots at distance
$\ll_n H^{-(4n-3)/6}$. All the roots can be chosen positive, or the two
close roots can be chosen nonreal with all the other roots positive.
We also construct monic irreducible examples. For a squarefree family
$F(T,X)\in\Z[T,X]$ of positive degree in $T$, let $e(F)$ denote
the exponent for which the least distance
between two roots of $F(t,X)$ is $H(F(t,X))^{-e(F)+o(1)}$ as
$t\to+\infty$. Among families of degree
$n$ in $X$ and degree three in $T$, the maximum of $e(F)$ is
$(2n-1)/3$. It is $(4n-3)/6$ for families irreducible over $\Q(T)$,
and $(2n-2)/3$ for monic families of odd degree $n\ge3$.
For arbitrary degree in $T$, we prove $e(F)\le(3n-1)/4$.
Two roots in different irreducible factors over $\C(T)$ have
separation exponent strictly less than $2n/3$. If $E(n)$ denotes the
supremum of $e(F)$ over squarefree families of degree $n$ in $X$,
then $E(n)/n$ tends to $\sup_{d\ge2}E(d)/d\in[2/3,3/4]$.
\end{abstract}
\maketitle

\noindent\textbf{Use of artificial intelligence.}
The research was carried out under human direction from the choice of
topic and research questions to the selection of results for the paper.
OpenAI's ChatGPT 6.2 Astra developed the constructions and proofs and
drafted the manuscript. Anthropic's Claude Fable 5.2 reviewed the
manuscript, checked examples, and suggested improvements to the proofs
and to the comparison with known results. The human review did not
include an independent check of every proof.

\section{Introduction}

Let $P\in\Z[X]$ be squarefree of degree $n\ge2$, with complex roots
$\alpha_1,\ldots,\alpha_n$. Its height $H(P)$ is the largest absolute
value of its coefficients, and its root separation is
\[
                 \sep(P)=\min_{i<j}|\alpha_i-\alpha_j|.
\]
For $H(P)>1$ define $e(P)$ by $\sep(P)=H(P)^{-e(P)}$. Let $e(n)$
be the upper limit of $e(P)$ as $H(P)\to\infty$ over squarefree
integer polynomials of degree $n$. Write $e_{\rm irr}(n)$ for the
corresponding upper limit over irreducible polynomials and
$e_{\rm irr}^*(n)$ for the upper limit over monic irreducible polynomials.

Mahler's inequality gives $e(n)\le n-1$ \cite{Mahler}. For $n\ge4$,
Bugeaud and Dujella constructed reducible polynomials giving
$e(n)\ge(2n-1)/3$ \cite[Theorem~1]{BDred}. The two close roots lie in
different factors, one of which is linear. For irreducible polynomials
they obtained $e_{\rm irr}(n)\ge n/2+(n-2)/(4(n-1))$ for
$n\ge4$ \cite[Theorem~1]{BDirr}. Our construction gives
\[
                 e_{\rm irr}(n)\ge \frac{4n-3}{6}\qquad(n\ge2).
\]
For $n\ge5$ this improves their bound for irreducible polynomials.
It falls short of their reducible bound by $1/6$.

The construction in Section~\ref{cu:section} starts with the cubic
$X=z(z-1)^2$. For small positive $X$ it has two inverse branches near
$z=1$. We construct a rational function $T=B(z)/C(z)$ so that the two
values of $1/T$ on these branches agree to high order. At a fixed
large real value $T=t$, the corresponding two values of $X$ are at
distance of order $|t|^{-(2n-3/2)}$, while the height of the polynomial
is of order $|t|^3$. One sign of $t$ gives $n$ positive roots. The
other gives $n-2$ positive roots and a pair of nonreal conjugates.

Using $X=z^3-z$ in Section~\ref{mo:section}, we obtain
\[
 e_{\rm irr}^*(n)\ge
 \begin{cases}
       (2n-2)/3 & \text{for odd } n\ge3,\\
       (2n-4)/3 & \text{for even } n\ge4.
 \end{cases}
\]
These bounds improve Bugeaud and Dujella's bound
$e_{\rm irr}^*(n)\ge n/2-1/4$ for odd $n\ge5$ and even $n\ge8$
\cite[Theorem~3]{BDred}. For $n=3$, Bugeaud and Mignotte proved
$e_{\rm irr}^*(3)\ge3/2$ \cite[Theorem~4]{BMM}.
For reducible monic polynomials, Bugeaud and Dujella obtained
$(2n-3)/3$ in even degrees $n\ge6$ and $(2n-5)/3$ in odd degrees
$n\ge7$ \cite[Theorem~2]{BDred}. Our irreducible construction falls
short of the former by $1/3$ and exceeds the latter by one.
In degrees $5,7,9$, the reducible monic examples of Dujella and
Pejkovi\'c give $7/3,17/5,31/7$, respectively \cite[(3.2)]{DPmonic}.
Our monic irreducible examples give $8/3,4,16/3$ in those degrees.

We now consider $F\in\Z[T,X]$, squarefree in $\Q(T)[X]$, of degree
$h\ge1$ in $T$ and degree $n\ge2$ in $X$. Define its separation
exponent by
\[
              e(F)=\lim_{t\to+\infty}
                \frac{-\log\sep(F(t,X))}{\log H(F(t,X))},
\]
where $t$ runs through the positive integers. For all sufficiently large
$t$, the specialization is squarefree of degree $n$ and has height
$H(F(t,X))\asymp_F t^h$. Here we use the height of the specialization
itself. If the coefficients of $F$ in $X$ are coprime in $\Q[T]$,
B\'ezout's identity bounds their common divisor at every integer $t$
by a fixed integer, so passing to the primitive part gives the same
exponent.
To see that the limit exists, put $u=1/T$. By the Newton--Puiseux
theorem \cite[\S3.1]{PR}, the roots have convergent Laurent expansions
in $u^{1/q}$ near zero, with coefficients in a number field, for some
positive integer $q$. The difference of any two distinct roots has a first nonzero
term $c u^s$. Their distance at $T=t$ is asymptotic to $|c|t^{-s}$,
so their separation exponent is $s/h$. The number $he(F)$ is the
largest such order $s$.

Let $E(n)$ be the supremum of $e(F)$ over these families, and write
$E_{\rm red}(n)$ and $E_{\rm irr}(n)$ for the suprema over reducible
and irreducible families in $\Q(T)[X]$, respectively. We call $F$
absolutely irreducible when it is irreducible in $\C[T,X]$.
If $F$ is irreducible over $\Q(T)$, Hilbert's irreducibility theorem,
applied to its primitive part in $\Q[T][X]$, gives arbitrarily large
positive integers $t$ for which $F(t,X)$ is irreducible over $\Q$
\cite[Lemma~4]{HIT}. Replacing $T$ by $-T$ gives negative integers of
arbitrarily large absolute value.

In the notation of Pejkovi\'c \cite{PQ34}, $E(n)=e^{\rm poly}(n)$.
His results give $E_{\rm irr}(3)=E(3)=2$ and $E_{\rm red}(4)=E(4)=5/2$
\cite[Theorem~2.1 and Corollary~3.6]{PQ34}.
In degree four he constructs an irreducible family with exponent $9/4$,
and proves $e(F)\le5/2-1/(2h)$ for every squarefree family
\cite[Proposition~3.1 and Theorem~3.5]{PQ34}. In particular, his
irreducible quartics improve on the value $13/6$ given by
Theorem~\ref{cu:main} in that degree.

When $h=3$, Theorem~\ref{co:optimal} gives the exact maxima
$(2n-1)/3$ for all squarefree families and $(4n-3)/6$ for irreducible
families. For odd $n\ge3$, Proposition~\ref{co:monic} gives the monic
maximum $(2n-2)/3$, attained by an absolutely irreducible family. The main
estimate comes from an auxiliary polynomial whose first coefficients
vanish when evaluated at one root. The order of the difference between
two roots controls how many of the same coefficients vanish at the
second root. The degree of the resultant limits the total order of
vanishing.

For arbitrary $h$, Zhuang's bound over $\C(T)$ gives
$e(F)\le n-1-n/(40n+2)$ for $n\ge4$
\cite[Corollary~8.1.2]{Zhuang}. Take the place at infinity and replace
$T$ by $T^m$. This multiplies both the order of the root difference
and the degree in $T$ by $m$. Taking $m$th roots and letting
$m\to\infty$ removes the multiplicative constant.
Theorem~\ref{up:uniform} gives
\[
                 e(F)\le\frac{3n-1}{4}-\frac{n-3}{4h}
                 \qquad(n\ge3).
\]
If the two roots lie in different irreducible factors over $\C(T)$,
Theorem~\ref{df:cross} gives $s/h\le2n/3-1/h$ for $n\ge3$. In the Bugeaud--Dujella
examples $h=3$ and equality holds. The two proofs use different
properties of the curve $F(T,X)=0$. The first bounds how long two
branches can agree in terms of the two degrees. For roots of different
factors we use the number of intersections of the two curves, together
with a theorem of Ruberman.

Finally, Theorem~\ref{tr:limits} shows that $E(n)/n$ and
$E_{\rm red}(n)/n$ have the same limit, and that this limit equals
$\limsup_{n\to\infty} E_{\rm irr}(n)/n$. Thus a single family of degree
$d$ with $e(F)>2d/3$ would improve the coefficient $2/3$ in every
sufficiently large degree. The same improvement would hold for
absolutely irreducible families in infinitely many degrees.

\section{Irreducible polynomials of every degree}\label{cu:section}

\begin{theorem}\label{cu:main}
For every $n\ge2$ there is an absolutely irreducible polynomial
$F\in\Z[T,X]$ of degree three in $T$ and degree $n$ in $X$
with the following property. For all real $t$ of sufficiently large
absolute value, two roots of $F(t,X)$ are at distance
$\asymp_n |t|^{-(2n-3/2)}$. The pair is real for one sign of $t$ and consists of
nonreal conjugates for the other. The polynomial $F(t,X)$ is
irreducible over $\Q$ for infinitely many integers $t$ of each sign.
For integers $t$ of sufficiently large absolute value, its primitive part has
height $\asymp_n |t|^3$.
In particular,
\[
                        e_{\rm irr}(n)\ge (4n-3)/6.
\]
\end{theorem}

Put $f(z)=z(z-1)^2$. For small positive $x$, the equation $f(\xi)=x$ has two roots
$u,v$ near $1$ and a third root $z$ near $0$. We construct a rational
function $S=A/B$, with $B(1)\ne0$, for which
$A(u)B(v)-A(v)B(u)=c(u-v)z^{2n-2}$. Thus $S(u)-S(v)$ vanishes to higher order than $u-v$ as $x\to0$. The same identity for
$f(z)=z(z-1)(z+1)$ will be used in the monic case.

\begin{lemma}\label{mo:kernel}
Let $d\ge2$, $N=2d-2$ and $f(z)=z(z-1)(z-\epsilon)$, where
$\epsilon\in\{1,-1\}$. For an indeterminate $x$ let
\[
 V_d=\left\{P\in\Q[z]:\deg P\le d,\quad
        \sum_{f(\xi)=x}\frac{\xi^N P(\xi)}{f'(\xi)}=0\right\}.
\]
The space $V_d$ has a basis consisting of polynomials of degrees $d$ and
$d-1$. Any two polynomials $A,B$ forming a basis are coprime, and for some
$c\in\Q\setminus\{0\}$ we have
\begin{equation}\label{eq:threepoints}
          A(u)B(v)-A(v)B(u)=c(u-v)z^N
\end{equation}
whenever $z,u,v$ are the three roots of $f(\xi)=x$.
\end{lemma}

\begin{proof}
Put $H_j(x)=\sum_{f(\xi)=x}\xi^j/f'(\xi)$. Setting $z=1/t$ in the
partial fraction expansion of $1/(f(z)-x)$ gives
\[
  \sum_{j\ge0}H_j(x)t^j=\frac{t^2}{(1-t)(1-\epsilon t)-xt^3}.
\]
For $0\le j\le d$ the degree of $H_{N+j}(x)$ is at most $d-2$.
For $P\in V_d$, we show that the coefficients of $z^{d-1}$ and $z^d$
determine the remaining coefficients. Equating the coefficients of
$1,x,\ldots,x^{d-2}$ in the definition of $V_d$ gives a linear system
whose matrix has entries $[x^r]H_{N+j}$ for $0\le r,j\le d-2$.

For $\epsilon=1$, expansion of the generating function in powers of $x$
gives $[x^r]H_{N+j}=\binom{2d-3+j-r}{2r+1}$. For $\epsilon=-1$ the
entry vanishes unless $r$ and $j$ have the same parity. For $r=2i+e$
and $j=2l+e$, with $e\in\{0,1\}$, it is $\binom{d-2+l-i}{2i+e}$.
Grouping even and odd indices separately in this case, we obtain in both
cases square matrices of the form
\[
 \left(\binom{L+l-i}{2i+e}\right)_{0\le i,l<k},
       \qquad 2(k-1)+e\le L,\qquad e\in\{0,1\}.
\]
The $(i,l)$ entry counts paths from $(-l,0)$ to $(L-i,2i+e)$
with steps $(1,0)$ and $(1,1)$. By the Gessel--Viennot lemma
\cite{LGV}, the determinant is a signed count of families of disjoint
paths. Only the identity permutation of the endpoints can occur.
Indeed, of two disjoint paths, the one starting farther left must be
above the other wherever both are defined. If it ended at the lower
endpoint, which lies farther to the right, this would already fail
when the other path reached the higher endpoint. At least one such
family exists. The $i$th path takes $2i+e$ diagonal steps followed by
horizontal steps. Thus the determinant is positive.
The two highest coefficients can now be prescribed arbitrarily, and
every nonzero polynomial in $V_d$ has degree at least $d-1$.

Choose $A,B$ of degrees $d,d-1$, respectively. For the three roots
$z,u,v$ put
\[
 D(z)=\frac{A(u)B(v)-A(v)B(u)}{u-v}.
\]
This is a symmetric polynomial in $u,v$ of total degree at most $N$.
As $u+v=1+\epsilon-z$ and $uv=(z-1)(z-\epsilon)$, it is a polynomial
in $z$ of degree at most $N$. To prove \eqref{eq:threepoints}, we first compare $D$ at two roots.
In the equation defining $V_d$, take first $P=A$ and then $P=B$.
Multiply the first equation by $B(v)$ and the second by $A(v)$
and subtract. The term indexed by $v$ disappears. The two remaining
terms give
\[
 \frac{z^N(z-v)}{f'(z)}D(u)+
 \frac{u^N(u-v)}{f'(u)}D(z)=0 .
\]
Here $D(u)=(A(z)B(v)-A(v)B(z))/(z-v)$. Cancelling the factors
$z-v$ and $u-v$ gives $u^N D(z)=z^N D(u)$.

Let $z\to0$ and choose another root $u$ of $f(\xi)=f(z)$ tending
to $1$. The equality $D(z)/z^N=D(u)/u^N$ shows that $D(z)/z^N$
is bounded at zero. As $\deg D\le N$, this gives $D(z)=cz^N$
with $c\in\Q$. To see that $c\ne0$, take large positive $x$.
The three roots of $f(\xi)=x$, divided by $x^{1/3}$, tend to the
three cube roots of unity. Since $A(\xi)/B(\xi)\sim k\xi$ for
some $k\ne0$, its three values are then distinct.

A common zero $\beta$ of $A,B$ would make $D(z)$ divisible by
\[
 (u-\beta)(v-\beta)
 =z^2+(\beta-1-\epsilon)z+(\beta-1)(\beta-\epsilon).
\]
If this monic quadratic divided $cz^N$, it would equal $z^2$.
Its linear coefficient would then give $\beta=1+\epsilon$, for which
the constant term is $\epsilon\ne0$. Thus $A,B$ are coprime.
Changing the basis multiplies the left side of \eqref{eq:threepoints}
by a nonzero rational constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cu:main}]
Apply the lemma with $d=n$ and $\epsilon=1$. Since the basis polynomials
are coprime, we may choose a basis $C,B$ with $C(1)=0$ and $B(1)\ne0$.
Put $S=C/B$. Near $z=1$ choose the square root of $z$ with value $1$
there. The function $q=(z-1)\sqrt z$ has derivative $1$ at $z=1$.
By the inverse function theorem we can write $z=z(q)=1+q+O(q^2)$,
and $f(z(q))=q^2$. Write $s(q)=S(z(q))$.
Let $z_0(x)$ be the analytic solution of $f(z_0(x))=x$ with $z_0(0)=0$.
As $f'(0)=1$, we have $z_0(x)=x+O(x^2)$. By \eqref{eq:threepoints},
\[
 s(q)-s(-q)=
 \frac{c\bigl(z(q)-z(-q)\bigr)z_0(q^2)^N}{B(z(q))B(z(-q))},
       \qquad N=2n-2 .
\]
The right side has a zero of order $2N+1$ at $q=0$. Since $s(0)=0$,
the first nonzero term of $s(q)$ cannot have degree one or three.
A zero of order at least four would give
$C=(z-1)^4P$, which is impossible for $n<4$. For $n\ge4$ the identity
$z^NC=f(z)^2z^{N-2}P$ would give $P\in V_{n-1}$ with
$\deg P\le n-4$, contrary to the lemma. Hence
$s(q)=a q^2+O(q^3)$ with $a\ne0$.

We now fix $y=s(q)$ and compare the two corresponding values of $x$.
Put $r=q\sqrt{s(q)/(aq^2)}$, taking the square root with value $1$
at $q=0$. Then $y=ar^2$ and $r=q+O(q^2)$. Denote by $J(q)$ the value
of $q$ corresponding to $-r$. Thus $J(q)=-q+O(q^2)$ and $s(J(q))=s(q)$.
For $s(w)=aw^2+O(w^3)$ the difference quotient at two nearby
points $w_1,w_2$ is $a(w_1+w_2)+O(\max(|w_1|,|w_2|)^2)$.
Applying this with $w_1=-q$ and $w_2=J(q)$ gives
\[
     s(-q)-s(J(q))=(-q-J(q))\bigl(-2aq+O(q^2)\bigr).
\]
The left side has a zero of order $2N+1$, so $q+J(q)$ has a zero of
order $2N$. The difference $q^2-J(q)^2$ therefore has order $2N+1$
in $q$. Its absolute value is of order $|y|^{N+1/2}$ because
$y\sim aq^2$. For small real $y$ with $y/a>0$, both values of $x$
are real. For $y/a<0$, the two values of $r$ are purely imaginary
and conjugate. Since the inverse functions have real Taylor coefficients,
the two distinct values of $x$ are then nonreal conjugates.

Clear the fixed denominators of $B,C$. Form the polynomial
\begin{equation}\label{eq:elimination}
 F(T,X)=\prod_{f(\xi)=X}\bigl(B(\xi)-TC(\xi)\bigr).
\end{equation}
The coefficients are symmetric polynomials with integer coefficients
in the three roots of the monic cubic $f(z)-X$, so they belong to
$\Z[X]$. The coefficient of $T^3$ is the nonzero product
$-\prod_{f(\xi)=X}C(\xi)$. To see the degree in $X$, factor
$B(z)-tC(z)=L\prod_{j=1}^n(z-b_j)$ for any $t$ for which the
degree is $n$. Since $\prod_{f(\xi)=X}(\xi-b_j)=X-f(b_j)$, we obtain
\[
             F(t,X)=L^3\prod_{j=1}^n (X-f(b_j)).
\]
This holds for all but at most one $t$, since $\max(\deg B,\deg C)=n$.
In particular, $\deg_XF=n$. Putting $t=1/y$ in the preceding
calculation now gives the asserted distance between two roots of $F(t,X)$.

Suppose that $F=GH$ in $\C[T,X]$. Substituting $X=f(z)$ and
$T=B(z)/C(z)$ gives zero, so one factor, say $G$, vanishes
identically after this substitution. For all but finitely many $x$,
the three roots $\xi$ of $f(\xi)=x$ are distinct, and
\eqref{eq:threepoints} gives three distinct values of $B(\xi)/C(\xi)$.
All three are roots of $G(T,x)$. It follows that $\deg_TG\ge3$.
Thus $H$ depends only on $X$. For each fixed $x$, the product in
\eqref{eq:elimination} is a nonzero polynomial in $T$, since $B$
and $C$ have no common zero. Hence $H$ has no complex zero and is
constant. This proves absolute irreducibility.

In particular the coefficients of $F$ as a polynomial in $X$ are
coprime in $\Q[T]$. By the Euclidean algorithm, some $\Z[T]$-linear
combination of them is a nonzero integer $m$. For integer $t$ the
greatest common divisor of the coefficients of $F(t,X)$ divides $m$.
Since $H(F(t,X))\asymp_n |t|^3$, its primitive part has the same
order of height.

Hilbert's irreducibility theorem, applied to $F(T,X)$ and $F(-T,X)$,
gives infinitely many irreducible specializations of each sign. Dividing
$2n-3/2$ by $3$ gives the lower bound for $e_{\rm irr}(n)$.
\end{proof}

\begin{corollary}\label{cu:allreal}
For all sufficiently large $|t|$, the polynomial in Theorem~\ref{cu:main}
has $n$ positive real roots for one sign of $t$, and $n-2$ positive real roots and two
nonreal conjugate roots for the other.
\end{corollary}

\begin{proof}
We locate the other $n-2$ roots by showing that $C$ has $n-2$ simple
zeros in $(4/3,\infty)$. For $z>4/3$, the other two solutions of
$f(\xi)=f(z)$ are $u$ and $\bar u$, where
\[
                  u=1-\frac z2+\frac i2\sqrt{z(3z-4)}.
\]
As $z$ increases from $4/3$ to infinity, $u$ traces an arc in the upper
half-plane starting at $1/3$, with $|u|\to\infty$ and $\arg u\to2\pi/3$.
The polynomial $C$ has no zero on the open arc, since $C(u)=0$ would
also give $C(\bar u)=0$, contradicting \eqref{eq:threepoints}.
The defining equation for $V_n$ gives
\[
       \frac{z^N C(z)}{f'(z)}
             =-2\operatorname{Re}\!\left(\frac{u^N C(u)}{f'(u)}\right),
                    \qquad N=2n-2 .
\]
We count zeros of the real part on the right by estimating the change
in the argument of $u^N C(u)/f'(u)$ along this arc.

For a real zero $b$ of $C$, the argument of $u-b$ lies between $0$
and $\pi$ and tends to $2\pi/3$. Thus its change is at least $-\pi/3$,
including the case $b=1/3$. For a nonreal conjugate pair $b,\bar b$, the
product $(u-b)(u-\bar b)$ starts on the positive real axis and has
imaginary part $2\operatorname{Im}(u)(\operatorname{Re}(u)-\operatorname{Re}(b))$.
Since $\operatorname{Re}(u)$ decreases strictly, this imaginary part
can change sign only once, from positive to negative. The product never
vanishes. Its continuous argument starts at zero and tends to
$-2\pi/3$ or $4\pi/3$. Summing over the zeros of $C$ with their
multiplicities, we find that the change in the argument of $C(u)$
is at least $-n\pi/3$.

Finally $f'(u)=(u-z)(u-\bar u)$. The second factor has constant
argument $\pi/2$, and the argument of the first changes from $\pi$
to $5\pi/6$. Hence the net change of the argument of $u^NC(u)/f'(u)$
is at least
\[
            \frac{2N\pi}{3}-\frac{n\pi}{3}+\frac{\pi}{6}
                  =(n-2)\pi+\frac{5\pi}{6}.
\]
By continuity, the argument takes at least $n-2$ distinct values
congruent to $\pi/2$ modulo $\pi$ in the interior of the arc. The real
part vanishes at each of these points. It follows that $C$ has at least
$n-2$ distinct zeros in $(4/3,\infty)$. Its double zero at $1$ accounts
for the rest of its degree, so all $n-2$ zeros are simple. For each such
zero $b$, the function $C/B$ has a simple zero at $b$, since $B(b)\ne0$.
Its local inverse gives a real solution of $C(z)/B(z)=1/t$ tending
to $b$ as $|t|\to\infty$. The corresponding roots of
$F(t,X)$ tend to the distinct positive numbers $f(b)$, as $f$ is
strictly increasing on $(4/3,\infty)$. When the remaining two roots are real,
they too are positive, since $x=q^2$ with $q$ real and nonzero.
\end{proof}

\subsection*{An irreducible sextic for every odd parameter}
For $v=z-1$ we have $x=v^2(1+v)$. When $n=6$ we may take
\begin{align*}
 C(v)&=v^2(34-272v+780v^2-938v^3+391v^4),\\
 B(v)&=19-171v+572v^2-852v^3+495v^4-7v^5-46v^6 .
\end{align*}
For the three roots $v,u,w$ of $v^2(1+v)=x$, substitution of
$u+w=-1-v$ and $uw=v(v+1)$ gives
\[
      \frac{C(u)B(w)-C(w)B(u)}{u-w}=-45885(1+v)^{10}.
\]
Since $C(v)/B(v)\sim(34/19)v^2$ at zero, the proof of
Theorem~\ref{cu:main} gives a sextic of height $\asymp |t|^3$ with two
roots at distance $\asymp |t|^{-21/2}$. For large positive $t$ this
pair is positive. The quartic $C(v)/v^2$ has alternating signs at
$1/3,2/5,1/2,1,2$, beginning with a positive value. Its four distinct
positive zeros give the four remaining roots as in
Corollary~\ref{cu:allreal}.
For odd $t$ the polynomial $B(v)-tC(v)$ reduces modulo two to
$g(v)=v^6+(v+1)^5$. Put $b=X^2+X$ and $a=b+1$. At each root of
$v^3+v^2=X$ we have $v g(v)=av+b$, by direct substitution.
Taking the product over the three roots and using their elementary
symmetric functions gives
\[
          X F(t,X) \equiv b^3+ab^2+Xa^3
                    =X(X^6+X^5+1)\pmod 2.
\]
Thus $F(t,X)$ reduces to $X^6+X^5+1$.
It has no root in $\mathbb F_2$. The only remaining possible
irreducible factors of degree at most three are $X^2+X+1$,
$X^3+X+1$ and $X^3+X^2+1$. Indeed, a cubic over $\mathbb F_2$
is irreducible precisely when it has no root there. Division by
the three displayed polynomials gives the respective nonzero remainders
$X+1$, $X+1$ and $X^2$. Thus the sextic is irreducible modulo two.
It follows that $F(t,X)$ is irreducible over $\Q$ for every
odd integer $t$.

\section{Monic irreducible polynomials}\label{mo:section}

\begin{theorem}\label{mo:thm}
For every $n\ge3$ there is an absolutely irreducible $F\in\Z[T,X]$, monic of
degree $n$ in $X$ and of degree three in $T$, with the following property.
For all sufficiently large positive $t$, all roots of $F(t,X)$ are real
and the distance between two of them is $\asymp_n t^{-M_n}$, where
\[
       M_n=\begin{cases}2n-2,&n\text{ odd},\\2n-4,&n\text{ even}.\end{cases}
\]
There is also an absolutely irreducible family, again monic in $X$ and
of the same degrees, for which a pair of nonreal conjugate roots is at
distance $\asymp_n t^{-M_n}$ for all sufficiently large positive $t$.
In both families the specialized polynomial is irreducible over $\Q$
for infinitely many positive integers $t$. Consequently $e^*_{\rm irr}(n)\ge M_n/3$.
\end{theorem}

\begin{proof}
It suffices to arrange that $\deg B=n>\deg C$. Clear the denominators of
$B$ and $C$. The leading coefficient $L$ of $B-TC$ in $z$ is then
a nonzero integer independent of $T$. By \eqref{eq:elimination}, the
leading coefficient of $F$ in $X$ is $A=L^3$. Thus $A^{n-1}F(T,X/A)$
is monic in $X$ and has integer coefficients.

Take $f(z)=z^3-z$ and let $d\ge3$ be odd. By Lemma~\ref{mo:kernel},
$V_d$ has a basis consisting of an odd polynomial $B$ of degree $d$
and an even polynomial $C$ of degree $d-1$. Indeed, the even and odd
parts of each element of $V_d$ belong to $V_d$, and every nonzero
element has degree at least $d-1$. At $x=0$ the defining equation for
$C$ gives $C(1)=C(-1)=0$. These zeros are simple. Otherwise
$C=(z^2-1)^2P$, which is impossible when $d=3$. For $d\ge5$, the
identity $z^{2d-2}C=f(z)^2z^{2d-4}P$ would give $P\in V_{d-1}$ with
$\deg P\le d-5$, contrary to the lemma. Since $B$ and $C$ are coprime
and $B(0)=0$, we have $B(\pm1)\ne0$ and $C(0)\ne0$.

Let $z_0,z_+,z_-$ be the three solutions of $f(z)=x$ near $x=0$, numbered so that
$z_0(0)=0$, $z_+(0)=1$ and $z_-(0)=-1$. Put $s_\pm(x)=C(z_\pm(x))/B(z_\pm(x))$.
By \eqref{eq:threepoints},
\[
 s_+(x)-s_-(x)=
 \frac{c(z_+(x)-z_-(x))z_0(x)^{2d-2}}
      {B(z_+(x))B(z_-(x))}.
\]
Since $z_0$ has a simple zero, $s_+-s_-$ vanishes to order $2d-2$ at zero.
Both $s_+$ and $s_-$ have simple zeros there. Their derivatives at zero
are therefore equal and nonzero. This common derivative is rational,
so we may multiply $C$ by a rational constant to make it one.
If $p=s_+^{-1}(y)$ and $q=s_-^{-1}(y)$, then
$s_-(p)-s_-(q)=(s_--s_+)(p)$. As $p,q\to0$, the quotient
$(s_-(p)-s_-(q))/(p-q)$ tends to $s_-'(0)=1$. Since $p$ has a simple zero in $y$,
$p-q$ vanishes to order $2d-2$ in $y$. Taking $y=1/t$ and $d=n$
gives the asserted distance for odd $n$.

For even $n\ge4$ take $d=n-1$ and replace $C,B$ by
\[
 C_1(z)=zC(z),\qquad B_1(z)=zB(z)+\frac{C(z)}{z^2-1}.
\]
These polynomials have degrees $d$ and $d+1$ and are coprime.
Indeed, $B_1(0)=-C(0)\ne0$. At $z=\pm1$, the equalities
$s_\pm'(0)=1$ and $f'(\pm1)=2$ give $C'(z)=2B(z)$ and hence
$B_1(z)=2zB(z)\ne0$. At every other zero of $C_1$ we have
$B_1(z)=zB(z)\ne0$. On the two inverse branches the values of
$C_1/B_1$ are $x s_\pm(x)/(x+s_\pm(x))$. Both have derivative
$1/2$ at zero, and their difference is
\[
        \frac{x^2(s_+(x)-s_-(x))}{(x+s_+(x))(x+s_-(x))}.
\]
This difference vanishes to order $2d-2=2n-4$. Since both derivatives
are nonzero, the inverse functions give the asserted distance as in the odd case.

We next show that all roots are real for sufficiently large $|t|$.
In both constructions $d=2m+1$ is odd, so $C(z)=P(z^2)$ for a
polynomial $P$ of degree $m$. For $z>2/\sqrt3$ the other two
solutions of $f(u)=f(z)$ are $u,\bar u$, where $\operatorname{Im}u>0$.
Set
\[
 w=\bar u^2=1-z^2/2+iz\sqrt{3z^2-4}/2.
\]
As $z$ increases, $w$ describes an arc in the upper half-plane from
$1/3$ to infinity. Its real part decreases strictly and its argument tends
to $2\pi/3$. By \eqref{eq:threepoints}, $P(w)$ has no zero on the open
arc. The estimate in the proof of Corollary~\ref{cu:allreal} therefore
gives $\Delta\arg P(w)\ge-m\pi/3$. The defining equation for $V_d$ gives
\[
 \frac{z^{4m}C(z)}{f'(z)}
       =-2\operatorname{Re}\!\left(\frac{w^{2m}P(w)}{3w-1}\right).
\]
The argument of $3w-1$ changes from $\pi/2$ to $2\pi/3$. Hence the
change in the argument of the quotient is at least
$2m(2\pi/3)-m\pi/3-\pi/6=m\pi-\pi/6>(m-1)\pi$. Its real part
vanishes at least $m-1$ times. Thus $C$ has at least $m-1$ distinct
zeros in $(2/\sqrt3,\infty)$. Their negatives and $\pm1$ account for
all $2m$ zeros of $C$, so each is simple. In even degree $C_1=zC$
has the additional simple zero $0$. Since the denominator has degree
one more than the numerator, $C/B$ (or $C_1/B_1$) also has a simple
zero at infinity, as can be seen by putting $z=1/w$ and expanding at
$w=0$. For sufficiently small real $1/t$, each of these simple real
zeros gives one real solution of $C/B=1/t$ (or
$C_1/B_1=1/t$). Their images under $f$ are the roots of the polynomial in \eqref{eq:elimination}.

Write $S=C/B$ in odd degree and $S=C_1/B_1$ in even degree. In both
cases $S$ is odd. Hence $\widetilde f(w)=i f(iw)=w^3+w$ and
$\widetilde S(w)=i S(iw)$ have rational coefficients and the same degrees
as $f$ and $S$. Indeed, every odd rational function can be written as
$zR(z^2)$ for some rational function $R$. The two zeros of
$\widetilde S$ at $w=\pm i$ give
inverse branches interchanged by complex conjugation. For real $1/t$
near zero, their $\widetilde f$-values are distinct complex conjugates.
The substitutions multiply both coordinates by nonzero constants, so
the difference vanishes to the same order as before.

For odd $n$, identity \eqref{eq:threepoints} shows that $S$ takes
three distinct values at the three roots of $f(z)=x$ for all but
finitely many $x$. The same holds for even $n$, since the map
$s\mapsto xs/(x+s)$ is one-to-one for $x\ne0$ wherever it is defined.
The substitutions using $i$ preserve this property. Thus the
factorization argument following \eqref{eq:elimination} proves
absolute irreducibility in all cases. Hilbert's irreducibility theorem
gives infinitely many positive integer specializations that are
irreducible over $\Q$.
The change of scale at the beginning of the proof multiplies all root
distances by $|A|$ and preserves the separation exponent.
\end{proof}

\section{Sharp bounds for families of degree three in the parameter}\label{df:section}
Let $F$ have degree $h$ in $T$ and degree $n$ in $X$.
Divide the coefficients of $F$, considered as a polynomial in $X$, by
their greatest common divisor in $\Q[T]$, and denote the quotient by
$F_0$. Put $a=\deg_T F_0\le h$. If $a=0$, all the roots are constant
and $e(F)=0$. Otherwise, choose an integer $c$ at which the coefficient
of $T^a$ in $F_0$ does not vanish. With $u=1/T$ and $v=1/(X-c)$,
the polynomial
\[
                    P(u,v)=u^av^n F_0(1/u,c+1/v)
\]
has degree $a$ in $u$, since $F_0(0,X)$ is nonzero by primitivity.
The coefficient of $v^n$ in $P(0,v)$ is the nonzero value used to
choose $c$, and $P(u,0)$ is nonzero because $\deg_X F_0=n$.
Thus $P$ has degree $n$ in $v$, and neither $u$ nor $v$ divides it.
The substitutions are invertible when $uv\ne0$. Since neither $T$ nor
$X-c$ divides $F_0$, the irreducible factors of $F_0$ correspond to those
of $P$, over $\Q$ as well as over $\C$. All roots of $P$ stay bounded
as $u\to0$, since $P(0,v)$ has degree $n$. For two roots we have
\[
 v_1-v_2=\frac{X_2-X_1}{(X_1-c)(X_2-c)}.
\]
If $e(F)>0$, take a pair for which the difference in $X$ has order
$he(F)$. The transformed difference has the same order for a finite
common limit, and greater order at a common pole. In either case its
order $M$ satisfies $M\ge he(F)$.

For later use, let $P(u,v)$ be squarefree of degree $d$ in $u$ and
$b\ge2$ in $v$, with $\deg_v P(0,v)=b$. Its discriminant with
respect to $v$ is a nonzero polynomial of degree at most $2d(b-1)$
in $u$, by homogeneity in the coefficients of $P$.
All roots $v_1,\ldots,v_b$ of $P$ are bounded at
zero, where the leading coefficient of $P$ is nonzero. Hence
\begin{equation}\label{up:disc}
                   \sum_{i<j}\ord_u(v_i-v_j)\le d(b-1).
\end{equation}
We recall the two properties of the resultant used below. If $P$ has
leading coefficient $p(u)$ and roots $v_1,\ldots,v_b$, then
\[
 \Res_v(P,G)=p(u)^{\deg_v G}\prod_{j=1}^b G(u,v_j).
\]
For nonzero $G$, the resultant vanishes identically exactly when $P,G$
have a common factor of positive degree in $v$. Otherwise its degree in
$u$ is at most $b\deg_uG+(\deg_v G)\deg_uP$. Indeed, each term of the Sylvester
determinant uses $\deg_v G$ coefficients of $P$ and $b$ of $G$.

\begin{lemma}\label{lem:close-factor}
Let $P\in\C[u,v]$ be irreducible, of degree $d\ge1$ in $u$ and
$b\ge2$ in $v$, and suppose that $P(0,v)$ has degree $b$.
Let $M$ be the order at $u=0$ of the difference of two roots.
If $M>d(b-1)/2$, then $2M$ is an integer and
\[
                       \lfloor M\rfloor\le(d-1)(b-1).
\]
\end{lemma}
\begin{proof}
Since $M>d(b-1)/2$, \eqref{up:disc} shows that only one pair has order $M$.
The roots have convergent expansions in $u^{1/q}$ for a common $q$. Multiplication of $u^{1/q}$ by
$e^{2\pi i/q}$ permutes the roots and preserves the order of every
difference. Hence it fixes or interchanges the two chosen roots.

For an integer $m$ consider the polynomials $G\in\C[u,v]$ of degree
at most $m$ in $u$ and at most $b-1$ in $v$. Their coefficients form a
vector space of dimension $D=b(m+1)$. For every nonzero such $G$, irreducibility of $P$ and $\deg_v G<b$ give
\[
 R(u)=\Res_v(P,G)\ne0,\qquad \deg R\le bm+d(b-1).
\]
If both roots are fixed, only integral powers of $u$ occur, so $M$
is an integer. Choose $m$ so large that $D-1\ge M$. We can take a
nonzero $G$ so that the first $D-1$ coefficients of $G(u,v_1)$
vanish. Since
$G(u,v_1)-G(u,v_2)$ is divisible by $v_1-v_2$, the order of
$G(u,v_2)$ is at least $M$. All other factors in the product for $R$
are bounded at zero. Thus $D-1+M\le bm+d(b-1)$, giving
$M\le(d-1)(b-1)$ in this case.

If the roots are interchanged, write them as $v(t)$ and $v(-t)$,
where $t^2=u$. Indeed, two applications of the substitution fix
each root, so only powers of $u^{1/2}$ occur. The first odd term of $v(t)$ has degree $2k+1=2M$.
In every series $G(t^2,v(t))$ the coefficients of
$t,t^3,\ldots,t^{2k-1}$ vanish. Take $m$ so large that
$L=D-1+k>2k$. Requiring the series to vanish to order at least $L$
therefore imposes at most $L-k=D-1$ homogeneous linear conditions.
Choose a nonzero solution $G$. The product
$G(t^2,v(t))G(t^2,v(-t))$ then vanishes to order at least $L$ in $u$.
Hence $D-1+k\le bm+d(b-1)$, which gives $k\le(d-1)(b-1)$.
\end{proof}

For every $h\ge2$, Lemma~\ref{lem:close-factor} gives the exact
maximum $2-3/(2h)$ for the separation exponent of an absolutely
irreducible cubic family of degree $h$ in the parameter. Indeed, the
order $M$ is at most $\max\{h,2h-3/2\}=2h-3/2$. To attain it, take
$F_h$ from Theorem~\ref{cu:main} with $\deg_X F_h=h$ and put
\[
                     G_h(T,X)=T^hX^3F_h(1/X,1/T).
\]
The polynomial $F_h$ is absolutely irreducible and divisible by
neither variable. Interchanging the variables and taking reciprocals
therefore gives an absolutely irreducible $G_h$ of degrees $h,3$
in $T,X$, respectively. In the notation of the construction,
$1/T=q^2$, and the two roots $s(q),s(-q)$ of $G_h$ have difference
of order $4h-3$ in $q$. Hence $e(G_h)=(4h-3)/(2h)$.

\begin{lemma}\label{lem:fixedh}
Let $F\in\Z[T,X]$ be squarefree over $\Q(T)$, of degree $h\ge2$
in $T$ and degree $n\ge2$ in $X$. Then
\[
                         h e(F)\le (h-1)(n-1)+1.
\]
\end{lemma}
\begin{proof}
We may assume $e(F)>0$ and use the bounded coordinate $v$.
For two roots of one irreducible factor, Lemma~\ref{lem:close-factor}
bounds the order of their difference by
$\max\{h(n-1)/2,(h-1)(n-1)+1/2\}$.
For roots of two distinct factors of degrees $(d_1,b_1)$ and
$(d_2,b_2)$, the resultant gives $M\le d_1b_2+d_2b_1$. If one
factor is independent of $u$, it is linear in $v$ and $M\le h$.
Otherwise all four degrees are positive and
\begin{align*}
 (d_1+d_2-1)(b_1+b_2-1)+1
    &-(d_1b_2+d_2b_1)\\
    &=(d_1-1)(b_1-1)+(d_2-1)(b_2-1)\ge0.
\end{align*}
Since $d_1+d_2\le h$ and $b_1+b_2\le n$, both cases give the
asserted bound.
\end{proof}

\begin{theorem}\label{co:optimal}
Let $F\in\Z[T,X]$ be squarefree over $\Q(T)$, with
$\deg_TF=3$ and $\deg_XF=n\ge2$. Then
\[
 e(F)\le \frac{2n-1}{3}.
\]
If $F$ is irreducible over $\Q(T)$, then
\[
 e(F)\le \frac{4n-3}{6}.
\]
Both upper bounds are attained for every $n\ge2$.
\end{theorem}

\begin{proof}
The first bound is Lemma~\ref{lem:fixedh} with $h=3$. For the second
assume that $F$ is irreducible over $\Q(T)$ and $e(F)>0$. Choose
two roots in the bounded coordinate $v$ whose difference has order
$M\ge3e(F)$. If they lie in the same irreducible factor over $\C$
of degrees $(d,b)$, Lemma~\ref{lem:close-factor} gives
\[
 M\le\max\{d(b-1)/2,(d-1)(b-1)+1/2\}\le 2n-3/2 .
\]

If they lie in distinct factors, recall that the primitive polynomial
$P$ in $u,v$ is irreducible over $\Q$. Its irreducible factors over
$\C$ are conjugate over $\Q$. To see this, substitute $v=u^{a+1}$,
where $a=\deg_u P\le3$. The monomials in each factor give distinct
powers of $u$, so the factor can be recovered from the resulting
univariate polynomial. Normalize the latter to be monic. Its
coefficients are algebraic numbers, being symmetric functions of
roots of a polynomial in $\Q[u]$. Thus each normalized bivariate
factor has algebraic coefficients. The product of the distinct
Galois conjugates of such a factor is rational and hence exhausts
the factorization of $P$. If there are $r>1$ factors, each has
degrees $(a/r,n/r)$. Since $r$ divides $a\le3$, we have $a/r=1$.
The resultant then gives $M\le 2n/r\le n$.

The general bound is attained by the Bugeaud--Dujella families for
$n\ge4$ \cite[proof of Theorem~1]{BDred}. Their construction also
covers $n=2,3$. Put $D=T^2+3T+1$ and $x=(T+2)/D$. For $j=1,2$ the
family of degree $j+1$ is $(DX-T-2)p_j(X)$, where
\[
           p_1(X)=(T+1)X-1,\qquad p_2(X)=TX^2+TX-1 .
\]
In both cases $p_j(x)=(-1)^{j-1}D^{-j}$. The positive root $y_j$ of
$p_j$ tends to zero, and $p_j'(w)\sim T$ uniformly between $x$ and
$y_j$. Thus $|x-y_j|\sim T^{-(2j+1)}$, as required.
Theorem~\ref{cu:main} gives equality in the irreducible case for
all $n\ge2$.
\end{proof}

\begin{proposition}\label{co:monic}
Let $F\in\Z[T,X]$ be squarefree over $\Q(T)$, monic of degree $n\ge3$
in $X$, and of degree three in $T$. Then
\[
                         e(F)\le\frac{2n-2}{3}.
\]
For every odd $n\ge3$, equality is attained by an absolutely
irreducible family.
\end{proposition}

\begin{proof}
Put $N=2n-2$. Suppose that two roots have difference of order greater
than $N$ in $u=1/T$. If they lie in one irreducible factor over
$\C[T,X]$ of degrees $(d,b)$, Lemma~\ref{lem:close-factor} gives the
bound $\max\{d(b-1)/2,(d-1)(b-1)+1/2\}$ after the change to $v$.
It exceeds $N$ only if $(d,b)=(3,n)$. For roots in different factors
the resultant bound is at most three if one factor is independent
of $T$. Otherwise their degrees can be ordered so that $d_1=1$ and
$d_2\le2$. Then $b_2+d_2b_1\le2n-b_2$, which can exceed $N$ only
for $(d_1,b_1)=(1,n-1)$ and $(d_2,b_2)=(2,1)$. Both factors can be
taken monic in $X$. The second then has a polynomial root of degree two
in $T$, whereas every root of the first is $O(|T|)$ by Cauchy's bound.
It remains to consider an absolutely irreducible $F$.

Let $M$ be the order after the change to $v=1/(X-c)$.
Lemma~\ref{lem:close-factor} and its proof show that $M=N+1/2$ and
that the two expansions are $v(t),v(-t)$, with $u=t^2$. The first
odd term of $v(t)$ has degree $2N+1$. To see that $t$ is a local
parameter on this branch, let $p(t^2)$ be the Taylor polynomial of
$v(t)$ through degree $2N$. Then $(v-p(u))/u^N$ has order one in $t$.
We have $v(0)\ne0$. Indeed, if $v(t)$ had a zero of
order $l\ge1$ in $t$, the original difference would have order
$M-l<N$ in $u$.

We show that $u$ and $X$ are rational functions of a single parameter.
In the function field $L=\C(u,v)$, a nonconstant function $g$ has
$[L:\C(g)]$ zeros and equally many poles, counted with multiplicity
on all branches, including those at infinity
\cite[Theorem~1.4.11]{Stichtenoth}. Thus $u$ and $v$ have $n$ and
three poles, respectively, counted with multiplicity. Every nonzero
polynomial $G(u,v)$ of degrees at most $m,n-1$ has at most
$K=nm+3(n-1)$ zeros, since its total pole order is at most $K$.
The space of these polynomials has dimension $D=n(m+1)$, and $K=D-1+N$.
Take $m$ with $K-1>2N$. Requiring $G(t^2,v(t))$ to vanish to order
at least $K-1$ imposes at most $K-1-N=D-2$ conditions, since its
coefficients of $t,t^3,\ldots,t^{2N-1}$ already vanish.
Choose two independent solutions $G_0,G_1$. Their ratio $z=G_1/G_0$
is nonconstant because $\deg_v P=n$. For all but finitely many
$\lambda\in\C$, the zeros of $z-\lambda$ lie away from the chosen
branch and the poles of $G_0$. They are additional zeros of
$G_1-\lambda G_0$. Hence
\[
                      K-1+[L:\C(z)]\le K,
\]
which proves $L=\C(z)$.

Every pole of $X$ lies over $u=0$, since $F$ is monic in $X$.
If there were two distinct poles, both would give $(u,v)=(0,0)$.
Choose a nonzero linear combination of $G_0,G_1$ vanishing at
$(0,0)$. It would have at least $K-1$ zeros at the chosen branch and
one at each pole, since $v(0)\ne0$ on that branch. This exceeds $K$.
Take the unique pole of $X$ as $z=\infty$. Since $[L:\C(X)]=3$,
$X$ is a cubic polynomial in $z$. At the chosen branch
$X(t)=c+1/v(t)$ has first odd term of degree $2N+1$, and
$X(t)-X(0)$ has order at most three. Its order is therefore two.
Affine changes of $z$ and $X$ now give $X=f(z)=z(z-1)^2$, with the
chosen branch at $z=1$. Write $u=C(z)/B(z)$ in lowest terms.
This rational function has degree $n$, a double zero at $1$, and a
zero at infinity. In particular $\deg C\le n-1$.

Take the three solutions $z,\xi,\eta$ of $f(s)=x$ with $z\to0$
and $\xi,\eta\to1$ as $x\to0$. The two values of $u$ near $1$
have difference of order $N+1/2$ in $x$. Indeed, in the parameter $t$
we have $x=A(t^2)+t^{2N+1}E(t^2)$ with $A'(0)E(0)\ne0$.
At fixed $x$ the two parameter values satisfy $t_2/t_1\to-1$.
Subtracting the expressions for $x$ gives
$t_1^2-t_2^2\sim -2E(0)t_1^{2N+1}/A'(0)$, as required.
As in Lemma~\ref{mo:kernel},
\[
 D(z)=\frac{C(\xi)B(\eta)-C(\eta)B(\xi)}{\xi-\eta}
\]
is a polynomial of degree at most $N$. Since $\xi-\eta$ has order
$1/2$ in $x$, $B(1)\ne0$ and $z\sim x$, we obtain $D(z)=c_0z^N$
with $c_0\ne0$. Multiply the numerator identity by $C(z)$ and sum
cyclically over $z,\xi,\eta$. The left side cancels. Using
$f'(z)(\xi-\eta)=f'(\xi)(\eta-z)=f'(\eta)(z-\xi)$ on the right
gives
\[
                 \sum_{f(s)=x}\frac{s^N C(s)}{f'(s)}=0.
\]
Thus $C$ belongs to the space $V_n$ of Lemma~\ref{mo:kernel} with
complex coefficients and vanishes at $1$. Its basis polynomials are
coprime, so this condition defines a one-dimensional subspace.
The proof of Corollary~\ref{cu:allreal} gives a polynomial of
degree $n$ spanning that subspace. This contradicts $\deg C\le n-1$.
Theorem~\ref{mo:thm} gives equality for odd $n$.
\end{proof}

\section{Upper bounds for arbitrary degrees}\label{sec:uniform}

\begin{theorem}\label{up:uniform}
Let $F\in\Z[T,X]$ be squarefree over $\Q(T)$, of degree $h\ge1$ in $T$ and degree $n\ge2$ in $X$. Then $e(F)\le(3n-1)/4$. For $n\ge3$ we have
\[
                   e(F)\le \frac{3n-1}{4}-\frac{n-3}{4h}.
\]
\end{theorem}

A curve with local equation $y^2=z^{j+1}$ has a singularity of type
$A_j$ for $j\ge1$. Let $K(D)$ be the largest $j$ that occurs on a
plane curve of total degree $D$. Gusein-Zade and Nekhoroshev proved
$15/28\le\limsup_{D\to\infty} K(D)/D^2\le3/4$ \cite{GuseinZade}.
Orevkov raised the lower bound to $7/12$ \cite[\S5]{Orevkov}.
Astashov also constructed examples with prescribed degrees in each
variable \cite[Theorem~4]{Astashov}. We need an upper bound in
terms of those two degrees that also applies when other branches
pass through the same point.

\begin{lemma}\label{lem:bidegree-contact}
Let $P\in\C[u,v]$ be squarefree, with degrees $a,n\ge1$ in $u,v$, respectively. Suppose that in analytic coordinates $z,y$ centred at a point of $P=0$, its equation has a factor $y^2-z^k$, where $k\ge2$. Then
\[
            k-1\le \left\lfloor\frac{3an-a-n+1}{2}\right\rfloor .
\]
\end{lemma}

\begin{proof}
Make a fractional linear change in each variable, keeping the given point finite. Choose the new fibres at $0$ and $\infty$ in each variable to avoid the singular points, to meet the curve transversely and to have all four of their crossings off the curve. This is possible since a reduced curve has only finitely many exceptional fibres in each projection. After clearing denominators, the two degrees are still $a,n$. All four corner coefficients of the rectangle $[0,a]\times[0,n]$ are nonzero, and the coefficients of $u^a$ and of $v^n$ have only simple nonzero roots in the other variable. The polynomial is therefore convenient and nondegenerate at infinity. It follows that it is cohomologically tame \cite[p.~199]{Sabbah}, hence spectrally tame \cite[Proposition~3.2.5]{BNR}. The zero fibre has only isolated singularities because it is reduced. We can thus apply the spectral inequality of \cite[Theorem~4.3.1]{BNR}.

For $1\le i<a$ and $1\le j<n$ put $w_{ij}=\max\{i/a,j/n\}$. Form a list $S$ containing $w_{ij}$ and $2-w_{ij}$ for each pair, together with $a+n-1$ copies of $1$. For any irrational $0<x<1$, the spectral inequality gives
\[
 \#\{1\le j<k:x<1/2+j/k<x+1\}
 \le \#\{s\in S:x<s<x+1\},
\]
where entries are counted with multiplicity. On the right, $S$ is the spectrum at infinity in the convention with entries in $(0,2)$, by~\cite[Theorem~5.16]{MT}. The list can also be read directly from~\cite[Table~1, $e=0$]{BM} by counting the pairs with each given value of $\max\{i/a,j/n\}$.

On the left, $1/2+j/k$ are the entries for $y^2-z^k$~\cite[p.~252]{BHL}. If the local equation is $(y^2-z^k)H$ with $H(0,0)=0$, replace $H$ by $H+\varepsilon$. For small $\varepsilon\ne0$ the equation at the origin has just the indicated factor. Local semicontinuity~\cite[Theorem~4.1.1]{BNR} therefore bounds its contribution by that of the original equation.

Take $x=1/2+\eta$ irrational, with $\eta>0$ smaller than $1/k$ and than every nonzero $|w_{ij}-1/2|$. All $k-1$ local entries lie in $(x,x+1)$. The global list has $2an-a-n+1$ entries. By its symmetry about $1$, we must subtract one entry for each $w_{ij}\le1/2$ and one for each $w_{ij}<1/2$. The total number subtracted is
\[
 \left\lfloor\frac a2\right\rfloor\left\lfloor\frac n2\right\rfloor+
 \left\lfloor\frac{a-1}2\right\rfloor\left\lfloor\frac{n-1}2\right\rfloor
 =\left\lceil\frac{(a-1)(n-1)}2\right\rceil .
\]
This gives the asserted bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{up:uniform}]
Suppose $e(F)>0$. Use the polynomial $P(u,v)$ of Section~\ref{df:section}, with $u=1/T$ and $v=1/(X-c)$. Its degrees are $1\le a\le h$ and $n$, and its roots are bounded at $u=0$. Let $M$ be the largest order of their pairwise differences. Then $he(F)\le M$. For $n=2$, the discriminant bound~\eqref{up:disc} gives $M\le a$ and hence $e(F)\le1$.

Let $n\ge3$. If $2M\le a(n-1)$, then $4M\le 2a(n-1)\le 3an-a-n+3$. Otherwise~\eqref{up:disc} shows that exactly one unordered pair attains $M$. Continuation around $u=0$ preserves this pair. Its mean $m(u)$ and its squared difference are therefore convergent power series in $u$. Write the latter as $4u^k W(u)$ with $k=2M$ an integer and $W(0)\ne0$. Taking a local square root of $W$, the coordinates $z=u$ and $y=(v-m(u))/\sqrt{W(u)}$ give the factor $y^2-z^k$. Lemma~\ref{lem:bidegree-contact} gives $4M\le3an-a-n+3$ in this case as well. Since $he(F)\le M$ and $a\le h$, the result follows.
\end{proof}

For roots in different factors, the resultant bounds the order of their
difference by the total number of intersections of the two curves,
counted with multiplicity. When the order $s$ exceeds $hn/2$, a small
translation splits the contact into $s$ simple intersections. A second
bound follows by enclosing these intersections in a single disc and
applying a theorem of Ruberman.

\begin{theorem}\label{df:cross}
Let $F\in\Z[T,X]$ be squarefree over $\Q(T)$, of degree $h\ge1$ in
$T$ and $n\ge2$ in $X$. If two roots belong to different irreducible
factors over $\C(T)$, the order of their difference in $u=1/T$ is
strictly less than $2hn/3$. For $n\ge3$ it is at most $2hn/3-1$.
\end{theorem}

\begin{proof}
We may assume that the order is positive. Pass to the bounded
coordinate $v$ of Section~\ref{df:section}, and denote the order
of the transformed difference by $s$. It is at least the original
order. Let $p,q$ be the degrees of the two factors $A,B$ in $u$, and
let $m,\ell$ be their degrees in $v$, respectively. Put
\[
             I=p\ell+qm,\qquad J=pm+q\ell.
\]
Their resultant has degree at most $I$ in $u$. Its order at zero is
the sum of the orders of all $m\ell$ differences between a root of $A$
and a root of $B$, since both leading coefficients are nonzero there.
In particular, $s\le I$ and $I+J=(p+q)(m+\ell)\le hn$.
If $n=2$, then $m=\ell=1$ and $I\le h$. A factor independent of $u$
is linear in $v$ and again $I\le h$. These cases give both asserted
bounds whenever applicable. We may therefore take $p,q\ge1$ and
$n\ge3$. Then $hn\ge6$, so $s\le hn/2$ suffices.

Suppose that $s>hn/2$. Since $2s>I$, the chosen pair is the only
one from the two factors whose difference has order at least $s$.
Continuation around zero preserves each factor and hence fixes each
root of the pair. Write the two roots as convergent power series
$f(u),g(u)$. In particular, $s$ is an integer. Also $I>J$, so we
may label the factors so that $p>q$ and $\ell>m$.

We first separate the chosen pair from all the other roots on a disc
containing $s$ intersections. Write $f-g=u^s E(u)$ with $E(0)\ne0$.
Choosing a holomorphic $s$-th root of $E$ near zero gives a local
coordinate $z=uE(u)^{1/s}$ in which $f-g=z^s$. Translate the curve $B$
by $\varepsilon>0$ in the $v$-coordinate. The graphs of $f$ and
$g+\varepsilon$ now meet at the $s$ solutions of $z^s=\varepsilon$.
Put $\rho=\varepsilon^{1/s}$. In the annulus
$\rho/2<|z|<2\rho$, these two graphs are at distance at most
$(2^s+1)\varepsilon$ in each fibre. Every other root of either factor
is farther away.
Indeed, before translation its difference from $f$ has order
$\lambda<s$. For a root of $B$ this follows from uniqueness of the
pair. For another root of $A$ apply uniqueness to its difference from
$g$ and use $f-g=z^s$. Its distance from $f$ on the annulus is
therefore $\gg\rho^\lambda$, uniformly on its Puiseux branches.
As $\varepsilon\to0$, this is arbitrarily large compared with
$\varepsilon$, even after the translation.

Choose $\varepsilon$ sufficiently small. Cut the annulus along a ray
between two successive solutions and take a closed disc $D$ with
smooth boundary in the cut annulus containing all $s$ solutions in
its interior. Over $D$ the tube $|v-f|\le(2^s+2)\varepsilon$ contains
just the two chosen graphs, one from each curve. We can now perturb
the coefficients of both equations slightly and generically, keeping
their bidegrees. In $\mathbf P^1(\C)\times\mathbf P^1(\C)$ the
resulting curves are smooth, connected and transverse to each other
by Bertini's theorem for the two systems of positive bidegree.
Inside the tube each still has one simple root over every point of
$D$. Their difference stays nonzero on $\partial D$ and, by
Rouch\'e's theorem, still has $s$ zeros in $D$. There are $I$ intersections
in all, by the intersection formula for curves of the two bidegrees.

Reverse the orientation of the second curve. Remove the two graph
discs over $D$ and join their boundaries by the straight segment
between the two roots in each fibre over $\partial D$. These segments
form an embedded annulus. The tube is free of other sheets, and the
two boundary orientations agree with this gluing. The surface is now
connected. At each of the remaining $I-s$ transverse intersections
take local complex coordinates $x,y$ in which the original sheets are
the axes and the second is the $y$-axis. After its orientation is reversed,
the local smoothing $x\overline y=\delta$, for small $\delta\ne0$,
joins the two sheets by an oriented annulus. Replacing two small discs
by this annulus adds one handle to the connected surface.
A general curve of bidegree $(p,m)$ projects to the $u$-line with
degree $m$ and $2p(m-1)$ simple branch points, counted by its
homogeneous discriminant. Riemann--Hurwitz gives its genus
$(p-1)(m-1)$, and likewise $(q-1)(\ell-1)$ for the second curve.
Thus the resulting closed embedded oriented surface has genus
\[
                (p-1)(m-1)+(q-1)(\ell-1)+I-s.
\]
The first replacement takes place in the contractible tube over $D$,
and each later one in a small ball. Thus the projection degrees of
the resulting surface are the differences $m-\ell$ and $p-q$.
By Ruberman's theorem \cite[Corollary~1.3]{Ruberman}, an embedded
surface with nonzero projection degrees $i,j$ has genus at least
$(|i|-1)(|j|-1)$. Consequently
\[
          (p-q-1)(\ell-m-1)
          \le (p-1)(m-1)+(q-1)(\ell-1)+I-s.
\]
This gives $s\le 2J-2m-2q+1\le2J-3$. For example, when $m=q=1$
the two bounds for a contact of order $s>hn/2$ are $p\ell+1$
and $2(p+\ell)-3$. Adding $2s\le2I$ to $s\le2J-3$ yields
$3s\le2(I+J)-3\le2hn-3$, as required.
\end{proof}

\begin{proposition}\label{df:theorem}
Let $F$ be as in Theorem~\ref{up:uniform}. Suppose two roots belonging
to distinct irreducible factors over $\C(T)$ have difference of order
greater than $hn/2$ in $u=1/T$. Both factors can then be chosen over
$\Q(T)$, and both roots have convergent Laurent expansions in $u$ with
rational coefficients. Consequently a pair in distinct factors with
at least one root nonreal for arbitrarily large positive $T$ has
difference of order at most $hn/2$.

If $F$ is irreducible over $\Q(T)$ and has $r\ge2$ irreducible factors
over $\C(T)$, then $e(F)\le 2n/r^2$.
\end{proposition}

\begin{proof}
Use the bounded coordinate $v$ of Section~\ref{df:section} and let
$a\le h$ be the parameter degree after removing the common factor of
the coefficients. The transformed pair has order $M>hn/2$. The
discriminant bound \eqref{up:disc} gives a total order at most
$a(n-1)<hn$, so every other pair has smaller order. Continuation
around zero fixes the unordered pair and preserves each factor.
The two roots therefore have ordinary power series in $u$.

The coefficients of these series are algebraic numbers by the
Newton--Puiseux theorem \cite[\S3.1]{PR}. Every conjugation over $\Q$ preserves the
order of each difference and thus fixes the unordered pair.
If a conjugation interchanged its roots, the two factors would have
the same degrees $p,d$ in $u,v$. Their resultant would give
$M\le2pd\le an/2$, since $2p\le a$ and $2d\le n$. Thus each root
and its factor are fixed. The coefficients of the series and of the
factors, after one coefficient of each factor is scaled to one, are
rational. The formula $X=c+1/v$ gives the asserted Laurent expansions,
which take real values for all sufficiently large positive $T$.

For the last assertion the $r$ factors are conjugate over $\Q$, as in
the proof of Theorem~\ref{co:optimal}, so each has degrees $a/r,n/r$.
For roots in different factors the resultant bounds the order by
$2an/r^2$. For roots of one factor \eqref{up:disc} bounds it by
$(a/r)(n/r-1)$. Division by $h$ gives the result.
\end{proof}

\section{From one degree to all large degrees}\label{tr:section}

Orevkov used power substitutions and a linear change of variables to
produce $A_j$-singularities on plane curves of increasing total degree
\cite[Proposition~5.2]{Orevkov}. Here we increase the degree in $X$
while keeping the degree in $T$ fixed. The order of a single root
difference gives a lower bound in the new degrees.

\begin{proposition}\label{tr:amplification}
Let $F\in\Z[T,X]$ be squarefree over $\Q(T)$, with $\deg_XF=b\ge2$
and $e(F)>b/2$. For every sufficiently large $n$ there is a reducible
squarefree family of degree $n$ in $X$ and degree $b$ in $T$ with
exponent at least
\[
                         \frac{e(F)}b\,n-O_F(1).
\]
If $F$ is irreducible over $\Q(T)$, the same estimate holds for
absolutely irreducible families of degree $b$ in $T$ along an infinite
arithmetic progression of degrees $n$. If $e(F)\ge2b/3$, then $F$ has
an absolutely irreducible factor $A\in\Z[T,X]$ with $e(A)\ge e(F)$.
\end{proposition}

\begin{proof}
Put $h=\deg_TF$ and use the bounded coordinate of
Section~\ref{df:section}. The resulting polynomial $G(u,v)$ has
degrees $a,b$, where $1\le a\le h$, and its leading coefficient in
$v$ is nonzero at $u=0$. Its coefficients in $v$ have no common
zero in $u$, since the original equation was divided by the common
factor of its coefficients. Choose a pair of roots of $F$ whose
difference has order $he(F)$, and denote the corresponding roots
of $G$ by $v_1,v_2$. Then
\[
             M=\ord_u(v_1-v_2)\ge he(F)>ab/2.
\]
By \eqref{up:disc}, the sum of the orders of all pairs is at most
$a(b-1)$. Every other pair therefore has order strictly less than
$M$. Applying any conjugation over $\Q$ to the algebraic coefficients
of the Puiseux expansions preserves all orders and thus fixes the
unordered pair $\{v_1,v_2\}$. In particular its common value
$\theta$ at $u=0$ is rational. Continuation around $u=0$ also fixes
the pair, so it either fixes or interchanges its two members. Thus
$v_1$ and $v_2$ have power series in $u^{1/2}$.

If $v_1,v_2$ belong to the same absolutely irreducible factor, every
conjugation fixes that factor once a coefficient is normalized to
one. Its coefficients are algebraic, as in the proof of
Theorem~\ref{co:optimal}, and hence rational. When $e(F)\ge2b/3$,
Theorem~\ref{df:cross} shows that the two original roots do belong
to the same factor. Its primitive equation $A\in\Z[T,X]$ divides
$F$, and $1\le\deg_T A\le h$. The two roots give
$e(A)\ge he(F)/\deg_TA\ge e(F)$.

Choose $\lambda\in\Q\setminus\{0\}$ such that $G(\lambda,V)$ has
degree $b$ and has only simple roots. There are only finitely many
excluded values. Put
\[
  \widetilde G(U,V)=(1+U)^aG\bigl(\lambda U/(1+U),V\bigr).
\]
For any even integer $r>b$ with $r\ge4$, set
\[
  \phi(x)=\frac{\lambda x^r}{1+x^r},\qquad
  P_r(T,X)=T^b\widetilde G(X^r,\theta+1/T-X).
\]
After choosing a square root of $\lambda/(1+x^r)$ near zero, the two
functions $f_i(x)=x+v_i(\phi(x))-\theta$ have convergent power
series $x+O(x^2)$. Let $x_i(y)$ be their local inverses. Then
$x_i(y)\sim y$, and
\[
 \begin{aligned}
  x_1(y)-x_2(y)
   &\sim f_2(x_1(y))-f_2(x_2(y))\\
   &=(v_2-v_1)\bigl(\phi(x_1(y))\bigr).
 \end{aligned}
\]
The last expression has order $rM$ in $y$. Taking $y=1/t$ gives two
roots of $P_r(t,X)$ at distance $\asymp_{F,r} t^{-rM}$.

To compute the degrees, put $H_r(X,S)=\widetilde G(X^r,\theta+S-X)$.
The coefficient of $U^a$ in $\widetilde G(U,V)$ is $G(\lambda,V)$,
of degree $b$. The highest power of $X$ in $H_r$ is therefore
$X^{ar+b}$, with nonzero constant coefficient. In particular
$H_r(X,0)\ne0$. Also $\deg_SH_r=b$, by the substitution for $V$.
It follows that $P_r$ has degrees $b$ in $T$ and $ar+b$ in $X$,
and that $P_r(0,X)\ne0$.

The polynomial $\widetilde G(X^r,V)$ is squarefree over $\C(X)$
because the discriminant of $G(z,V)$ is nonzero at the transcendental
element $z=\phi(X)$. Its coefficients have no common zero in $X$.
For $1+X^r\ne0$ this follows from the corresponding property of $G$.
At $X^r=-1$ the polynomial specializes to $(-\lambda)^a$ times
the nonzero coefficient of $u^a$ in $G(u,V)$. Thus it is squarefree
in $\C[X,V]$. The substitution $V=\theta+S-X$ is invertible, and
replacing $S$ by $1/T$ preserves squarefreeness after denominators
are cleared since $P_r(0,X)\ne0$. After multiplication by a nonzero
integer, $P_r$ belongs to $\Z[T,X]$ and has exponent at least $rM/b$.

Given a sufficiently large $n$, take the largest even $r$ for which
$ar+b<n$. Then $k=n-ar-b$ satisfies $1\le k\le2a$.
Multiplication by $k$ distinct factors $X-c_i$, with integers $c_i$
chosen outside the constant roots of $P_r$, gives a reducible
squarefree family of the required degrees. Its exponent is at least
$rM/b\ge(n-b-k)e(F)/b$.

Finally suppose $F$ is irreducible over $\Q(T)$. Since $e(F)>b/2$,
Proposition~\ref{df:theorem} shows that $G$ is absolutely
irreducible. Take a root $v$ of $G(z,V)$ and put
$L=\C(z,v)$. At a simple root of $G(\lambda,V)$ the implicit
function theorem gives an embedding $L\subset\C((z-\lambda))$.
The polynomial $W^r-(\lambda-z)/z$ is Eisenstein at $z-\lambda$,
so it is irreducible over $\C((z-\lambda))$ and hence over $L$.
If $w^r=z/(\lambda-z)$, it follows that
$[L(w):L]=[\C(w):\C(z)]=r$. As $[L:\C(z)]=b$, we obtain
$[L(w):\C(w)]=b$. Thus $\widetilde G(w^r,V)$ is irreducible over
$\C(w)$. Its coefficients have no common zero, so it is irreducible
in $\C[w,V]$. The same changes of variables as above now give the
absolute irreducibility of $P_r$. Taking $n=ar+b$ proves the estimate
along the stated progression.
\end{proof}

\begin{theorem}\label{tr:limits}
We have
\begin{equation}\label{tr:common}
   \lim_{n\to\infty}\frac{E(n)}n
   =\lim_{n\to\infty}\frac{E_{\rm red}(n)}n
   =\limsup_{n\to\infty}\frac{E_{\rm irr}(n)}n
   =\sup_{d\ge2}\frac{E(d)}d.
\end{equation}
The common value belongs to $[2/3,3/4]$. It exceeds $2/3$ if and
only if some absolutely irreducible family $A\in\Z[T,X]$ satisfies
$e(A)>2\deg_X(A)/3$. Moreover, $E(n)\le2n/3+O(1)$ as $n\to\infty$
if and only if $E(d)\le2d/3$ for every $d\ge2$.
\end{theorem}

\begin{proof}
Write $C=\sup_{d\ge2}E(d)/d$. Since $E(3)/3=2/3$ and
Theorem~\ref{up:uniform} gives $E(d)/d\le3/4$, we have
$2/3\le C\le3/4$.
If $1/2<c<C$, choose a family $F$ of some degree $d$ with $e(F)>cd$.
Proposition~\ref{tr:amplification} gives
$\liminf_{n\to\infty}E_{\rm red}(n)/n\ge e(F)/d>c$.
Since $E_{\rm red}(n)\le E(n)\le Cn$, the first two limits equal $C$.

The absolutely irreducible examples of Theorem~\ref{cu:main} give
$\limsup_{n\to\infty} E_{\rm irr}(n)/n\ge2/3$.
If $C>2/3$, choose $2/3<c<C$ and a family $F$ of degree $d$
with $e(F)>cd$. Proposition~\ref{tr:amplification} gives an absolutely
irreducible factor $A$ with $e(A)>cd\ge c\deg_X A$. Applying the
same proposition to $A$ gives absolutely irreducible families in
infinitely many degrees with
$\limsup_{n\to\infty} E_{\rm irr}(n)/n\ge e(A)/\deg_X A>c$.
Letting $c$ tend to $C$ proves \eqref{tr:common}. Conversely, every
absolutely irreducible family with $e(A)>2\deg_X(A)/3$ gives $C>2/3$
by definition.

If $E(n)\le2n/3+O(1)$, the first limit in \eqref{tr:common} gives
$C\le2/3$. The definition of $C$ then gives $E(d)\le2d/3$ for all
$d\ge2$, and the converse follows at once.
\end{proof}

\bigskip
\noindent\textbf{Funding.}
T.~P. acknowledges support from the Croatian Science Foundation under
project IP-2022-10-5008 (TEBAG). He also acknowledges support from the
project ``Implementation of cutting-edge research and its application as
part of the Scientific Center of Excellence for Quantum and Complex
Systems, and Representations of Lie Algebras'' (Grant No.~PK.1.1.10.0004),
co-financed by the European Union through the European Regional
Development Fund under the Competitiveness and Cohesion Programme
2021--2027. This research was funded by the European Union through
NextGenerationEU under the National Recovery and Resilience Plan
2021--2026 (institutional grant of the Faculty of Science, University of
Zagreb, IK IA 1.1.3. Impact4Math).

\end{document}